\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}_2}
\newcommand{\AFF}{\mathrm{AFF}}
\newcommand{\R}{\mathsf{R}}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf{1}}
\DeclareMathOperator{\aff}{aff}

\title{An efficiently PAC-learnable class with constant robustness threshold under the uniform distribution}
\author{Omar Shehab\\ \small Hudson Valley Theorists, NY\\ \small \texttt{shehab@hvts.ai}}
\date{December 2026 (version 2)}

\begin{document}
\maketitle

\begin{abstract}
Gourdeau, Kanade, Kwiatkowska and Worrell study robust learning on the Boolean hypercube under the
exact-in-the-ball risk, where a test-time adversary may flip up to $\rho$ input bits. For monotone
conjunctions and decision lists the \emph{robustness threshold} under the uniform distribution is
$\Theta(\log n)$, and they ask whether every efficiently PAC-learnable class can be learned robustly
against a $\log n$-bounded adversary under the uniform distribution. We show that the answer is no.
The class of indicators of affine subspaces of $\F^n$ is properly and efficiently PAC-learnable
under every distribution, and under the uniform distribution it is robustly learnable with
$O\bigl(n^{\rho}(n+\log(1/\delta))/\eps\bigr)$ samples, yet every $\rho$-robust learner for it needs at
least $\tfrac12\max\{2^{\rho},(n/2\rho)^{\rho}\}$ samples. Hence the class is efficiently robustly
learnable exactly when $\rho=O(1)$, and at $\rho=\log n$ it needs $n^{\Omega(\log n)}$ samples. The lower
bound uses cosets of a product of Hamming codes: sets of density about $n^{-\rho}$ whose
radius-$\rho$ neighbourhood is the whole cube.
We place the result in a five-panel phase diagram of the hardness of binary classification with
halfspaces, reviewed in Section~\ref{sec:context}; it resolves one open region of that diagram.
\end{abstract}

\section{Setting and result}

Write $\{0,1\}^n=\F^n$, let $d_H$ be the Hamming distance and $B_\rho(x)=\{z: d_H(x,z)\le\rho\}$. Put
$N_\rho=|B_\rho(x)|=\sum_{i\le\rho}\binom ni\le (n+1)^{\rho}$.

\begin{definition}[Exact-in-the-ball robust risk {\cite{GKKW21,Gou23}}]
For $h,c:\{0,1\}^n\to\{0,1\}$, a distribution $D$ on $\{0,1\}^n$ and an integer $\rho\ge 0$,
\[
\R^{D}_{\rho}(h,c)=\Pr_{x\sim D}\bigl[\exists z\in B_\rho(x):\ h(z)\neq c(z)\bigr].
\]
\end{definition}
For $\rho=0$ this is the usual error of PAC learning \cite{Val84}. The same quantity is called the
error-region risk in \cite{DMM18}. It differs from the constant-in-the-ball risk
$\Pr_x[\exists z\in B_\rho(x): h(z)\ne c(x)]$ used, for example, in \cite{MHS19}. Throughout, $U$ is the uniform distribution and $\R_\rho=\R^{U}_\rho$.

\begin{definition}[Sample-efficient robust learning; robustness threshold {\cite{GKKW21,Gou23}}]\label{def:learn}
Fix $\rho:\mathbb{N}\to\mathbb{N}$. An algorithm $A$ is a sample-efficient $\rho$-robust learner for a
concept class $\mathcal C=\bigcup_n\mathcal C_n$ under a family of distributions $\mathcal D$ if there is
a polynomial $q$ such that for all $n$, $c\in\mathcal C_n$, $D\in\mathcal D_n$ and $\eps,\delta>0$, given
$m\ge q(n,1/\eps,1/\delta,\mathrm{size}(c))$ independent examples $(x,c(x))$ with $x\sim D$, the algorithm
outputs a polynomially evaluable $h$ with $\Pr[\R^{D}_{\rho(n)}(h,c)<\eps]>1-\delta$.
A function $\rho$ is a \emph{robustness threshold} for $\mathcal C$ under $\mathcal D$ if a
sample-efficient $\rho$-robust learner exists, and none exists for any budget $\rho'=\omega(\rho)$.
\end{definition}

Monotone conjunctions have robustness threshold $\Theta(\log n)$ under log-Lipschitz distributions,
which include the uniform distribution \cite{GKKW21}, and so do decision lists \cite{GKKW22a}. The lower
bound, a sample complexity exponential in $\rho$ under the uniform distribution, holds for every
superclass of monotone conjunctions \cite{GKKW22a}. The following question is asked in
\cite{GKKW21,GKKW22a} and stated as an open problem in \cite[Section~5.4]{Gou23}: \emph{is a
sample-efficient PAC-learning algorithm for a class $\mathcal C$ on $\{0,1\}^n$ also a sample-efficient
$\log(n)$-robust learning algorithm for $\mathcal C$ under the uniform distribution?}

\begin{definition}
$\AFF_n$ is the class of indicators $\one_V$ of sets $V=\{x\in\F^n: Ax=b\}$ with $A\in\F^{r\times n}$,
$b\in\F^{r}$ and $0\le r\le n$ (so $V$ is an affine subspace or empty), and $\AFF=\bigcup_n\AFF_n$.
The \emph{hull learner} outputs $h_S=\one_{\aff(S^+)}$, where $S^+$ is the set of positive examples in
the sample $S$ and $\aff$ is the affine hull over $\F$ (with $\aff(\emptyset)=\emptyset$).
\end{definition}
The class $\AFF_n$ is closed under intersection and the hull learner is its closure algorithm
\cite{HSW90}. Subcubes and parity constraints are affine, so $\AFF_n$ contains all conjunctions and
all parity functions. Each concept has a description of $O(n^2)$ bits, and $h_S$ is computed and evaluated by Gaussian
elimination in time polynomial in $n$ and the sample size.

\begin{theorem}\label{thm:main}
\begin{enumerate}[label=(\roman*),leftmargin=2.2em]
\item \emph{(PAC.)} For every distribution $D$ and target $c\in\AFF_n$, if
$m\ge \frac1\eps\bigl((n^2+n)\ln 2+\ln\frac1\delta\bigr)$ then $\Pr[\R^{D}_0(h_S,c)<\eps]\ge 1-\delta$.
\item \emph{(Robust upper bound.)} Let $\rho\ge 0$, $k=n+1+\lceil\log_2(4/\delta)\rceil$ and
$m\ge \frac{N_\rho}{\eps}\max\{2k,\ 8\ln(4/\delta)\}$. For every $c\in\AFF_n$, under the uniform
distribution, $\Pr[\R_\rho(h_S,c)<\eps]\ge 1-\delta/2$.
\item \emph{(Robust lower bound.)} Let $1\le\rho\le n$, $t=\lfloor\log_2(\lfloor n/\rho\rfloor+1)\rfloor$
and $r=t\rho$. For every (possibly randomised) algorithm that receives $m$ uniform examples there is
a target $c\in\AFF_n$ with
\[
\Pr\bigl[\R_\rho(h,c)\ge\tfrac12\bigr]\ \ge\ 1-\frac{m+1}{2^{r}},\qquad
2^{r}\ \ge\ \max\Bigl\{2^{\rho},\ \Bigl(\frac{n}{2\rho}\Bigr)^{\rho}\Bigr\}.
\]
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:threshold}
Under the uniform distribution, $\AFF$ has a sample-efficient (and polynomial-time) $\rho$-robust learner
for every constant $\rho$, and no sample-efficient $\rho$-robust learner for any $\rho=\omega(1)$. Thus
every constant function is a robustness threshold for $\AFF$. In particular $\AFF$ is efficiently
PAC-learnable but has no sample-efficient $\log(n)$-robust learner under the uniform distribution: with
$\rho=\lceil\log_2 n\rceil$, accuracy and confidence $\frac12$ already require $\tfrac12 (n/2\rho)^{\rho}$ samples.
\end{corollary}
\begin{proof}
For constant $\rho$, part (ii) gives sample size $O(n^{\rho}(n+\log(1/\delta))/\eps)$. Let
$\rho(n)\to\infty$ with $\rho\le n$. If $\rho\le\sqrt n/2$ then $(n/2\rho)^{\rho}\ge n^{\rho/2}$, and
otherwise $2^{\rho}>2^{\sqrt n/2}$; in both cases $2^{r}$ is superpolynomial in $n$. A learner meeting
Definition~\ref{def:learn} with $\eps=\delta=\frac12$ must satisfy $\Pr[\R_\rho(h,c)\ge\frac12]<\frac12$ for
every target, so by part (iii) it uses $m\ge 2^{r-1}$ examples, which exceeds every polynomial in $n$
(recall $\mathrm{size}(c)=O(n^2)$). Budgets above $n$ are equivalent to $\rho=n$.
\end{proof}

Sections~\ref{sec:upper} and~\ref{sec:lower} prove the theorem and Section~\ref{sec:remarks} discusses it.
Section~\ref{sec:context} places the result in a phase diagram of the hardness of binary classification;
Figure~\ref{fig:panel} there shows the change.

\section{Proofs of the upper bounds}\label{sec:upper}

\begin{lemma}\label{lem:inside}
For every sample $S$ labelled by $c=\one_V\in\AFF_n$ we have $\aff(S^+)\subseteq V$. Hence $h_S\in\AFF_n$,
$h_S$ is consistent with $S$, and $\{h_S\ne c\}\subseteq V$.
\end{lemma}
\begin{proof}
$S^+\subseteq V$ and $V$ is closed under affine combinations over $\F$, so $\aff(S^+)\subseteq V$.
Positive examples lie in $\aff(S^+)$, and negative examples lie outside $V$, hence outside $\aff(S^+)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(i)]
Padding $A$ with zero rows, every concept is given by a pair $(A,b)\in\F^{n\times n}\times\F^{n}$, so
$|\AFF_n|\le 2^{n^2+n}$. A fixed $g\in\AFF_n$ with $\R^D_0(g,c)\ge\eps$ is consistent with $m$
independent examples with probability at most $(1-\eps)^m\le e^{-\eps m}$. By the union bound (the standard argument for a
consistent learner over a finite class \cite{BEHW87}), with
probability at least $1-2^{n^2+n}e^{-\eps m}\ge 1-\delta$ no such $g$ is consistent with $S$, while
$h_S\in\AFF_n$ is consistent by Lemma~\ref{lem:inside}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(ii)]
If $V=\emptyset$ then $h_S=c$. Otherwise let $p=|V|/2^n$ and distinguish two cases.

\emph{Case $p<\eps/N_\rho$.} By Lemma~\ref{lem:inside}, if some $z\in B_\rho(x)$ has $h_S(z)\ne c(z)$
then $z\in V$, so $x$ lies in $V+B_\rho(0)$, a set of at most $|V|N_\rho$ points. Therefore
$\R_\rho(h_S,c)\le pN_\rho<\eps$ for every sample.

\emph{Case $p\ge\eps/N_\rho$.} The number $P$ of positive examples is binomial with mean
$\mu=mp\ge\max\{2k,8\ln(4/\delta)\}$. By the Chernoff bound $\Pr[P\le\mu/2]\le e^{-\mu/8}\le\delta/4$, so
$P\ge k$ with probability at least $1-\delta/4$. Conditioned on $P=j$, the positive examples are $j$
independent uniform points of $V$. Let $d=\dim V\le n$. If $d=0$ then $\aff(S^+)=V$ as soon as $j\ge1$.
If $d\ge1$ and $\aff(S^+)\ne V$, then all positive examples lie in a common affine hyperplane of $V$.
There are $2(2^{d}-1)<2^{d+1}$ such hyperplanes and each contains exactly half of $V$, so this has
probability at most $2^{d+1-j}\le 2^{n+1-k}\le\delta/4$ for $j\ge k$. Hence $h_S=c$, and
$\R_\rho(h_S,c)=0$, with probability at least $1-\delta/2$.
\end{proof}

\section{Proof of the lower bound}\label{sec:lower}

Let $1\le\rho\le n$, $t=\lfloor\log_2(\lfloor n/\rho\rfloor+1)\rfloor\ge1$, $L=2^{t}-1\le\lfloor n/\rho\rfloor$
and $r=t\rho$. Let $H_t\in\F^{t\times L}$ be the parity-check matrix of the Hamming code \cite{MS77}, whose columns
are all nonzero vectors of $\F^{t}$. Split the first $\rho L$ coordinates into $\rho$ blocks of length
$L$ and let
\[
H=\bigl(\,H_t\oplus\cdots\oplus H_t\ \big|\ 0\,\bigr)\in\F^{r\times n}
\]
act as $H_t$ on each block and as zero on the remaining $n-\rho L$ coordinates. For $a\in\F^{r}$ let
$c_a=\one[Hx=a]\in\AFF_n$. Since $2^{t}>(\lfloor n/\rho\rfloor+1)/2\ge n/(2\rho)$ and $t\ge1$, we have
$2^{r}\ge\max\{2^{\rho},(n/2\rho)^{\rho}\}$.

The next lemma is the fact that the covering radius of a direct sum of codes is at most the sum of
the covering radii \cite{CHLL97}, applied to $\rho$ Hamming codes of covering radius~$1$.

\begin{lemma}[Covering]\label{lem:cover}
For every $x\in\F^n$ and $a\in\F^{r}$ there is $z\in B_\rho(x)$ with $Hz=a$.
\end{lemma}
\begin{proof}
Write $a=(a_1,\dots,a_\rho)$ and let $x_1,\dots,x_\rho$ be the blocks of $x$. For each block $i$ let
$s_i=a_i+H_tx_i\in\F^{t}$. If $s_i\ne0$, then $s_i$ is a column of $H_t$, and flipping the corresponding
coordinate of block $i$ changes $H_tx_i$ to $a_i$. This flips at most one coordinate per block, hence
at most $\rho$ in total.
\end{proof}

\begin{lemma}[Disjointness]\label{lem:disjoint}
For $h:\F^n\to\{0,1\}$ let $G_a(h)=\{x:\ h(z)=c_a(z)\text{ for all }z\in B_\rho(x)\}$, so that
$\R_\rho(h,c_a)=1-|G_a(h)|/2^n$. The sets $G_a(h)$, $a\in\F^{r}$, are pairwise disjoint. Consequently
$\sum_a\bigl(1-\R_\rho(h,c_a)\bigr)\le1$, and at most one $a$ has $\R_\rho(h,c_a)<\frac12$.
\end{lemma}
\begin{proof}
If $x\in G_a(h)\cap G_{a'}(h)$ with $a\ne a'$, then $c_a=c_{a'}$ on $B_\rho(x)$. By Lemma~\ref{lem:cover}
there is $z\in B_\rho(x)$ with $Hz=a$, where $c_a(z)=1\ne0=c_{a'}(z)$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(iii)]
Let the algorithm be $A$, with internal randomness $\omega$. Draw $a\in\F^{r}$ uniformly and independently
of the examples $x_1,\dots,x_m$ and of $\omega$, and label the examples by $c_a$. Let $E$ be the event
that $Hx_i\ne a$ for all $i$; by the union bound $\Pr[\lnot E]\le m2^{-r}$. On $E$ all labels are $0$, so
the output equals $h_0=A\bigl((x_1,0),\dots,(x_m,0);\omega\bigr)$, which is independent of $a$. By
Lemma~\ref{lem:disjoint}, for every fixed $h_0$ at most one of the $2^{r}$ values of $a$ has
$\R_\rho(h_0,c_a)<\frac12$. Therefore
\[
\Pr\bigl[\R_\rho(h,c_a)<\tfrac12\bigr]\le\Pr[\lnot E]+\Pr\bigl[\R_\rho(h_0,c_a)<\tfrac12\bigr]\le\frac{m}{2^{r}}+\frac1{2^{r}},
\]
where the probability is over $a$, the examples and $\omega$. Hence some fixed $a$ satisfies
$\Pr[\R_\rho(h,c_a)<\frac12]\le(m+1)/2^{r}$ over the examples and $\omega$ alone.
\end{proof}

\section{Remarks}\label{sec:remarks}

\begin{remark}[Which reading of the question]
Read literally, about one given PAC learner, the question has a trivial negative answer that says nothing
about the class. Take $\mathcal C_n=\{0\}$ and let $C\subseteq\F^n$ be a coset of the Hamming code of
length $2^{s}-1\le n$, $s=\lfloor\log_2(n+1)\rfloor$, extended freely on the other coordinates; it has
density $2^{-s}<2/(n+1)$ and every radius-$1$ ball meets it. The algorithm that outputs $\one_C$ when
$\eps\ge 2/(n+1)$ and $0$ otherwise is a PAC learner for $\mathcal C$, but its output has $1$-robust risk
$1$ whenever $\eps\ge 2/(n+1)$. Theorem~\ref{thm:main}(iii) answers the reading that concerns the class:
for $\AFF$ no algorithm whatsoever is a sample-efficient $\log(n)$-robust learner.
\end{remark}

\begin{remark}[Why codes and not subcubes]
The lower bound for monotone conjunctions uses subcubes. A subcube of codimension $\ell$ has a
radius-$\rho$ neighbourhood of constant measure only if $\ell=O(\rho)$, that is, only if its density is
$2^{-O(\rho)}$; this is the source of the $\log n$ threshold there. A coset of a product of $\rho$ Hamming codes
has density at most $(2\rho/n)^{\rho}$, invisible to polynomially many samples as soon as $\rho\to\infty$,
and by Lemma~\ref{lem:cover} its radius-$\rho$ neighbourhood is everything. An isoperimetric argument
for a positive answer would have to exclude such sets. Since $\AFF$ contains the monotone conjunctions, the
$2^{\Omega(\rho)}$ lower bound of \cite{GKKW22a} already applies to it and gives threshold $O(\log n)$;
Theorem~\ref{thm:main}(iii) improves the bound to $n^{\Omega(\rho)}$. $\AFF$ also contains the parities, whose
threshold is $n$. Enlarging a class can only lower its threshold; here it drops from $n$ and from
$\log n$ to a constant, because the larger class contains concepts that are very sparse and yet have
a large $\rho$-neighbourhood.
\end{remark}

\begin{remark}[Tightness]
For $\rho\le n^{1-\Omega(1)}$ the bounds in (ii) and (iii) give sample complexity $n^{\Theta(\rho)}$ for
constant $\eps$ and $\delta$.
\end{remark}

\begin{remark}[What remains open]
Parities and majorities are exactly learnable under the uniform distribution and so have threshold $n$
\cite{GKKW21,Gou23}; conjunctions and decision lists have threshold $\Theta(\log n)$; $\AFF$ has a constant
threshold. Whether halfspaces on $\{0,1\}^n$ are $\log(n)$-robustly learnable under the uniform
distribution remains open \cite{GKKW22a,GKKW22b}, as does a combinatorial parameter that characterises
the robustness threshold of a class under the uniform distribution \cite{Gou23}.
\end{remark}

\begin{remark}[Numerical checks]
The statements were also checked by exhaustive computation on small cubes. For seven parameter sets
with $n\le16$ the covering radius of the product code equals the number of blocks. For
$(t,\rho,n)\in\{(2,2,6),(2,3,9),(3,2,14),(1,4,6)\}$ and five hypotheses each, $\sum_a(1-\R_\rho(h,c_a))\le1$,
and among these hypotheses only a coset indicator attains equality or has risk below $\frac12$ for some coset. For
the hull learner with the sample size of (ii), $\eps=\delta=0.1$, $n\in\{10,12,14\}$, $\rho\in\{1,2\}$ and
$756$ random targets defined by $0$ to $n$ random parity constraints, no run had robust risk at least $\eps$ (largest value $0.019$).
\end{remark}

\section{Context: a phase diagram for binary classification}\label{sec:context}

Theorem~\ref{thm:main} resolves one open region of a larger picture. Figures~\ref{fig:before-top}
and~\ref{fig:before-bottom} show, in five panels, what is known about when binary classification with
halfspaces and their relatives is computationally or statistically feasible, as the picture stood before
this note. Each region is a published theorem; ``open'' marks parameter ranges between the best
algorithm and the best lower bound. Strip axes are schematic, and the two-dimensional plots drop
constants and lower-order factors. The panels concern agnostic noise \cite{KSS94}, Massart noise \cite{MN06}, hardness under learning with
errors (LWE) \cite{Reg09} and lower bounds for statistical-query (SQ) algorithms \cite{Kea98}. Dimensions
are written $d$, $N$ or $n$ as in the cited papers. This section reviews the diagram panel by panel;
Figure~\ref{fig:panel} then shows the one panel that this note changes.

\begin{figure}[p]
\centering
\includegraphics[width=\textwidth]{phase_before_top.png}
\caption{The phase diagram before this note, panels a--c. Pale: polynomial-time algorithm known. Hatched:
open. Mid-tone: hard for statistical-query algorithms only. Dark: hard under the stated assumption.
Panel b is drawn for $\log_2 d=16$.}
\label{fig:before-top}
\end{figure}

\paragraph{Panel a: one halfspace, arbitrary marginal.}
Without noise a halfspace is learned in polynomial time by linear programming \cite{MT94}, and random
classification noise is also tolerated \cite{BFKV98}. With agnostic (adversarial) label noise of rate
$\mathrm{OPT}$, a polynomial-time learner exists when $\mathrm{OPT}=O(\log d/d)$ \cite{KL93}. At the other
end, no polynomial-time algorithm achieves error $\frac12-1/\mathrm{poly}(d)$ already when
$\mathrm{OPT}=2^{-\log^{1-c}d}$, assuming hardness of refuting random $K$-XOR \cite{Dan16} or worst-case
hardness of lattice problems \cite{Tie23}; an earlier route through a stronger random-CSP assumption
\cite{DLS14} was invalidated by \cite{AOW15}. The range between $\log d/d$ and $2^{-\log^{1-c}d}$ is open.
For Massart noise of rate at most $\eta$, error $\eta+\eps$ is achievable in polynomial time
\cite{DGT19}. Error below a constant multiple of $\eta$ is hard under LWE \cite{DKMR22} and for
SQ algorithms \cite{DK22}; the sharp constant, error below $\eta$ itself, is so far
excluded only for SQ algorithms \cite{NT22}.

\paragraph{Panel b: one halfspace, Gaussian marginal, agnostic noise.}
For target error $\mathrm{OPT}+\eps$, $L_1$ polynomial regression runs in time $d^{O(1/\eps^2)}$
\cite{KKMS08,DKN10}, and this exponent is optimal for SQ algorithms \cite{DKPZ21}. Assuming
sub-exponential hardness of LWE, time $d^{\Omega(1/(\eps\sqrt{\log d})^{\alpha})}$ is necessary for
every $\alpha<2$ once $\eps\le 1/\log^{1/2+c}d$ \cite{DKR23}, with the same curve for homogeneous
halfspaces \cite{HJ26}; a lattice-based bound at $\eps\approx1/\sqrt d$ is given in \cite{Tie23}, and
under sparse learning parity with noise the exponent is $\Omega(\log(1/\eps))$ \cite{KK14}. Two gaps
remain between the reduction-based bounds and the algorithm: a factor of about $\log d$ in the
exponent, and the range $\eps>1/\sqrt{\log d}$, where only the sparse-parity bound applies. For relaxed targets the problem is easy: error
$(1+\mu)\mathrm{OPT}+\eps$ in polynomial time for each fixed $\mu$ \cite{Dan15}, and
$C\cdot\mathrm{OPT}+\eps$ in time $\mathrm{poly}(d/\eps)$ \cite{ABL17,DKS18}.

\paragraph{Panel c: intersections of $k$ halfspaces.}
In the noiseless, distribution-free setting, learning an intersection of $k$ halfspaces in dimension
$N$ is hard under worst-case lattice assumptions for $k=\omega(\log\log N)$ \cite{Tie24}, improving
$k=N^{\eps}$ \cite{KS09}; under hardness of refuting random $K$-SAT for $k=\omega(\log N)$
\cite{DSS16}; and under the existence of local pseudorandom generators for $k=\omega(1)$, with time
$n^{\Omega(k)}$ for constant $k$ under a related assumption \cite{DV21}. SQ algorithms need accuracy
$N^{-\Omega(k)}$ or exponentially many queries \cite{Tie24}. Whether a constant number of halfspaces,
even two, can be learned in polynomial time is open; the best algorithm runs in time
$2^{\sqrt N(\log N)^{O(k)}}$ \cite{APS26}. Under the Gaussian marginal with agnostic noise and constant
excess error, time $n^{O(\log k)}$ suffices \cite{KOS08} and is nearly necessary for SQ algorithms
\cite{HSSV22}.

\begin{figure}[!t]
\centering
\includegraphics[width=\textwidth]{phase_before_bottom.png}
\caption{The phase diagram before this note, panels d and e. Panel e is drawn for
$\log_2(1/\eps)=8$. Correction in version~2: the region of panel e marked open for Gaussian marginals has
since been closed by \cite{CY26}, for $\eps\le\sigma\le\frac12$; the picture is left as drawn for
version~1.}
\label{fig:before-bottom}
\end{figure}

\paragraph{Panel d: robust learning.}
Against an adversary who flips up to $\rho$ input bits at test
time, no non-trivial class is robustly learnable in the distribution-free setting even for $\rho=1$,
while monotone conjunctions and decision lists have threshold $\Theta(\log n)$ under log-Lipschitz
distributions \cite{GKKW21,GKKW22a}. Whether other efficiently PAC-learnable classes share this
threshold under the uniform distribution was open.

\paragraph{Panel e: smoothed agnostic learning.}
Here the learner competes with the best halfspace evaluated on inputs perturbed at scale $\sigma$
\cite{CKKMS24}. For Gaussian perturbations and sub-Gaussian marginals the best algorithm has exponent
$\tilde O(1/\sigma^2)\cdot\log(1/\eps)$ \cite{KW25}, against an SQ lower bound of
$\Omega((\sigma+\eps)^{-2}+\log(1/\eps))$ \cite{DK26}: a product against a sum. A recent draft of
Crainic and Yee \cite{CY26} closes this gap for Gaussian marginals: for $\eps\le\sigma\le\frac12$ the SQ
exponent is $\Theta((1+\log(\sigma/\eps))/\sigma^2)$, so the product form is correct, and the draft extends
the result to Gaussian scale mixtures. We learned of it after version~1 of this note, whose text and
Figure~\ref{fig:before-bottom} showed that region as open. For bit-flip perturbations on
the hypercube with uniform marginal the exponent is $O(\log(1/\eps)/\sigma)$, with an SQ lower bound
$\Omega(\log(1+\sigma/\eps^2)/\sigma)$ that matches for $\sigma\ge\eps$ \cite{Sin26}; an earlier algorithm had exponent
$\mathrm{poly}(1/(\sigma\eps))$ \cite{KM25}. We are not
aware of a reduction-based lower bound in this model.

\begin{figure}[!t]
\centering
\includegraphics[width=\textwidth]{robust_panel_before_after.png}
\caption{Panel d (a) before and (b) after this note. The axis is schematic. Affine subspaces are robustly
learnable under the uniform distribution with polynomially many samples only for constant $\rho$
(Theorem~\ref{thm:main}); whether halfspaces have threshold $\Theta(\log n)$ remains open \cite{GKKW22b}.}
\label{fig:panel}
\end{figure}

\paragraph{What this note changes.}
Only panel d changes (Figure~\ref{fig:panel}). The open strip ``other efficiently PAC-learnable classes''
is resolved in the negative by Theorem~\ref{thm:main}: affine subspaces are efficiently PAC-learnable but
are robustly learnable under the uniform distribution only against a constant budget. What stays open in
that panel is the threshold of halfspaces themselves \cite{GKKW22b}, the class around which the other
four panels are organised. The remaining open regions, in panels a, b, c and e, are untouched and will
be treated elsewhere.

\paragraph{Related work.} For budgets of order $\sqrt n\cdot\mathrm{polylog}(n)$ and above, sample lower bounds for
the same risk under the uniform distribution follow from concentration of measure, for any class that contains
pairs of concepts at every small distance \cite{DMM20}; conjunctions are an example there. The lower bound of
Theorem~\ref{thm:main}(iii) holds for every growing budget but is specific to $\AFF$. To our knowledge the
example has not appeared in the literature; we would be grateful for pointers if it is known.

\paragraph{Use of AI.} The construction, proofs, numerical checks and a first draft of this note were
produced with the assistance of Claude (Anthropic) and were reviewed by the author, who takes
responsibility for the content.

\end{document}